\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D50}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Exact equality in Bickle's degree bound for core-critical graphs},
pdfauthor={Daniel Cahill},pdfsubject={Combinatorics, graph theory}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\heading}[1]{\par\medskip\noindent{\large\bfseries\color{ink}#1}\par\nobreak\smallskip}
\newcommand{\Z}{\mathbb Z}
\fancypagestyle{first}{\fancyhead{}}
\begin{document}
\thispagestyle{first}
\begin{center}
{\LARGE\bfseries\color{ink}Exact equality in Bickle's degree bound\\[4pt]
for core-critical graphs\par}
\vspace{7pt}
{\large Daniel Cahill\par}
{\small Independent researcher, Ireland\par}
\end{center}
\begin{abstract}
A $k$-core-critical graph on $n$ vertices has at least $(k+1)n/(2k)$ vertices
of degree $k$. For $k\ge3$ and $n\ge k+1$, we show that a graph attaining
this value exactly exists if and only if $4k$ divides $(k+1)n$.
The construction pairs the degree-$k$ vertices and uses their common
neighbours to certify criticality. In particular, every positive multiple
of $4k$ gives equality, answering Conjecture~107 in Bickle's dissertation.
\end{abstract}

\heading{1\quad The equality problem}
All graphs are finite and simple. A graph $G$ is \emph{$k$-core-critical}
if its minimum degree is $k$ and every nonempty proper subgraph has
minimum degree less than $k$. Write $a(G)$ for the number of degree-$k$
vertices. Bickle~\cite[Theorem~105]{thesis} proved that
\[
  a(G)\ \ge\ \left\lceil\frac{(k+1)n}{2k}\right\rceil,\qquad n=|V(G)|.
\]
He asked whether this bound is sharp for infinitely many orders for
each $k>3$~\cite[Conjecture~107]{thesis}. His examples include infinite
families for $k=3,4$ and an example of order $2k$ for every odd $k\ge3$.

\begin{theorem}\label{main}
Let $k\ge3$ and $n\ge k+1$ be integers. There exists a $k$-core-critical
graph on $n$ vertices with $a(G)=(k+1)n/(2k)$ if and only if
$4k\mid(k+1)n$.
\end{theorem}
Taking $n=4kr$ for any positive integer $r$ yields $2(k+1)r$ vertices
of degree $k$, as required for Conjecture~107. When $(k+1)n/(2k)$ is
nonintegral, the question of attaining the rounded bound is separate.

The use of adjacent pairs and common neighbours builds on Bickle's
examples~\cite[pp.~61--62]{thesis}. The connectivity test in Section~3
allows the same argument to work at every admissible order. There is also
a distinct problem for \emph{$k$-collapsible} graphs, where only proper
induced subgraphs are tested. Zhan~\cite{zhan} treats that problem,
posed in~\cite[Conjecture~18]{collapsible}.

\heading{2\quad Why the divisibility condition is necessary}
Let $A$ be the degree-$k$ vertices and $B$ the remaining vertices, with
$a=|A|$ and $b=|B|$. An edge inside $B$ could be deleted without lowering
the minimum degree below $k$. Hence $B$ is independent. A vertex of $A$
with all its neighbours in $B$ could likewise be deleted, so every vertex
of $A$ has a neighbour in $A$. Counting edges between the two sets gives
\[
  (k+1)b\ \le\ |E(A,B)|=ka-2|E(G[A])|\ \le\ (k-1)a.
\]
If $a=(k+1)n/(2k)$, the two ends are equal. Every vertex of $B$ then
has degree $k+1$ and $G[A]$ is a perfect matching. Thus $a$ is even,
which gives $4k\mid(k+1)n$.

\newpage
\heading{3\quad A connectivity test for criticality}
Suppose $G[A]$ is a perfect matching, $B=V(G)\setminus A$ is independent,
and vertices in $A$ and $B$ have degrees $k$ and $k+1$, respectively.
Call each edge of $G[A]$ a \emph{pair}. Form a bipartite graph $H$ with
one vertex for each pair and one for each vertex of $B$. Join a pair to
$y\in B$ in $H$ precisely when $y$ is adjacent in $G$ to both members of
the pair. An adjacency to just one member contributes no edge to $H$.

\begin{lemma}\label{test}
If $H$ is connected, then $G$ is $k$-core-critical.
\end{lemma}
\begin{proof}
Suppose a nonempty proper induced subgraph has minimum degree at least
$k$. If it omits one member of a pair, it must omit its mate, since
the mate has only $k$ neighbours in $G$. Omitting a pair forces the
omission of every neighbour of that pair in $H$, as each loses two of
its $k+1$ neighbours. Conversely, omitting a vertex of $B$ forces the
omission of both members of each pair adjacent to it in $H$.

Starting from any omitted vertex, connectedness of $H$ thus forces
every vertex of $G$ to be omitted, contradicting nonemptiness. This
also rules out all subgraphs on a proper subset of the vertices, since
adding the missing edges on that subset cannot decrease degrees.
Deleting any edge lowers the degree of an endpoint in $A$ below $k$,
which excludes every proper spanning subgraph.
\end{proof}

\heading{4\quad Construction for odd \(\boldsymbol{k}\)}
Assume $k$ is odd and $4k\mid(k+1)n$. Put
\[
  p=\frac{(k+1)n}{4k},\quad b=n-2p=\frac{(k-1)n}{2k},
  \quad d=k-1,\quad e=\frac{k+1}{2}.
\]
These are positive integers with $pd=be$. Since $k$ and $k+1$ are
coprime, $k\mid n$. Hence $n\ge 2k$, so $d\le b$ and $e\le p$.

We build $H$ first. Label its parts $P_0,\ldots,P_{p-1}$ and
$B_0,\ldots,B_{b-1}$. Give $P_i$ the neighbours
\[
  B_{(id+j)\bmod b}\qquad (0\le j<d).
\]
These $d$ neighbours are distinct. As $i,j$ vary, the integers $id+j$
run once through $0,\ldots,pd-1$. Each residue modulo $b$ therefore
occurs $pd/b=e$ times, so every $B_j$ has degree $e$.

If there are two or more components, each contains a cycle since
$d,e\ge2$. Choose cycle edges $P_iB_j$ and $P_sB_t$ in two distinct
components and replace them by $P_iB_t$ and $P_sB_j$. Each component
remains connected after its chosen edge is removed. The new edges
join the components, preserve all degrees and introduce no parallel
edges. Repeating this operation yields a connected $H$.

Replace each $P_i$ by two adjacent vertices, each joined to all its
former neighbours. The new vertices have degree $1+d=k$ and the
vertices $B_j$ have degree $2e=k+1$. Lemma~\ref{test} applies. The
order is $2p+b=n$, and exactly $2p=(k+1)n/(2k)$ vertices have degree $k$.

\textit{Example.} For $k=5$ and $n=20$ the initial graph $H$ consists of
two copies of $K_{3,4}$. Switching $P_0B_0$ and $P_3B_4$ joins them.
The resulting graph $G$ has twelve vertices of degree five and eight
of degree six.

\newpage
\heading{5\quad Construction for even \(\boldsymbol{k}\)}
Now let $k\ge4$ be even. Since $\gcd(k+1,4k)=1$, the admissible orders
are $n=4kr$ for positive integers $r$. Each vertex of $B$ must have odd
degree $k+1$, so it cannot obtain all its neighbours from whole pairs.
We give it exactly one additional neighbour.

\textbf{One block.} Set $N=k-1$ and $m=k/2$. Take $N$ pairs
$A_i=\{u_i,v_i\}$ with $i\in\Z/N\Z$ and two further pairs $P,Q$.
Join the two members of each pair. The independent set consists of $2N$
vertices $X_i,Y_i$. The following table specifies all their neighbours.
In the middle column each listed pair contributes both members.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Vertex & Pairs contributing both members & Additional neighbour\\
\midrule
$X_i$ & $P,\ A_{i+1},\ldots,A_{i+m-1}$ & $u_i$\\
$Y_i$ & $Q,\ A_{i+1},\ldots,A_{i+m-1}$ & $v_i$\\
\bottomrule
\end{tabular}
\end{center}
All indices are modulo $N$. Since $1\le m-1<N$, the additional
neighbour lies outside the listed pairs. Each $X_i$ and $Y_i$ has
degree $2m+1=k+1$. Each member of $A_i$ has $2(m-1)$ neighbours
common to the pair, one further neighbour in $B$ and its mate, giving
degree $k$. Each member of $P$ or $Q$ has degree $N+1=k$.

For every $i$, the auxiliary graph $H$ contains the path
\[
 P\!-\!X_{i-1}\!-\!A_i\!-\!Y_{i-1}\!-\!Q .
\]
These paths cover all vertices of $H$, so $H$ is connected. The paths
for $i=1,2$ are internally disjoint and form a cycle through $PX_0$.
Deleting this edge leaves $H$ connected.

\textbf{Joining the blocks.} Keep the block unchanged for $r=1$.
For $r>1$ take $r$ disjoint copies indexed by $t\in\Z/r\Z$. In copy
$t$, remove the two edges from the members of $P_t$ to $X_{t,0}$ and
join both members instead to $X_{t+1,0}$. These changes preserve all
degrees and simplicity. In the auxiliary graph, each copy remains
connected after its edge is removed, and the new edges link all copies
cyclically. Lemma~\ref{test} gives core-criticality.

There are $2(k+1)r$ vertices of degree $k$ and $2(k-1)r$ of degree
$k+1$. Thus the order is $4kr$ and equality holds. This completes
the proof of Theorem~\ref{main}.\hfill$\square$
\par\medskip

\small
\textbf{Related work.} Bickle's research list~\cite{list} includes a submitted
manuscript, \emph{Core Critical Graphs}. Its contents could not be compared
with this construction. No claim of priority is made.

\begingroup
\renewcommand{\refname}
\endgroup
\textbf{AI disclosure.} OpenAI ChatGPT and Codex assisted materially in
deriving the constructions and proofs in Sections~2--5, checking finite
examples, reviewing the literature, and drafting and typesetting the text.

{\normalsize References}
\begin{thebibliography}{4}
\setlength{\itemsep}{1pt}
\bibitem{thesis} A. Bickle, \href{https://allanbickle.wordpress.com/wp-content/uploads/2016/05/dissertation4.pdf}{\emph{The $k$-Cores of a Graph}},
Ph.D. dissertation, Western Michigan University, 2010, pp.~59--62.
\bibitem{collapsible} A. Bickle, \href{https://allanbickle.wordpress.com/wp-content/uploads/2016/05/collapsiblepaper.pdf}{Collapsible graphs},
\emph{Congr. Numer.} \textbf{231} (2018), 165--172.
\bibitem{zhan} X. Zhan, A proof of Bickle's conjecture on collapsible graphs,
\href{https://arxiv.org/abs/2608.15629}{arXiv:2608.15629}, 2026.
\bibitem{list} A. Bickle, \href{https://allanbickle.wordpress.com/}{Research and publications}, item 49, accessed 21 December 2026.
\end{thebibliography}
\end{document}